\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Category Theory: Functors, Natural Transformations, the Yoneda Lemma, Adjunctions, and Universal Properties in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free, constructive Lean~4.37.1 formalization (\texttt{CategoryYoneda.lean}, namespace \texttt{CategoryTheory}) of universe-polymorphic category theory. Without Mathlib or external imports, we machine-check: (i) categories, isomorphisms with unique inverses, bijections, opposite categories, product categories, and the category of types \texttt{TypeCat}; (ii) covariant functors, preservation of isomorphisms, opposite functors, natural transformations, vertical and horizontal composition, whiskering, the interchange law, functor categories, and natural isomorphisms; (iii) covariant and contravariant hom-functors, the Yoneda and Coyoneda embeddings, the full Yoneda and Coyoneda lemmas with naturality in both arguments, full faithfulness and isomorphism reflection of the Yoneda embedding, and uniqueness of representing objects up to unique isomorphism; (iv) hom-set and unit--counit adjunctions, their explicit equivalence via the triangle identities, composition of adjunctions, and uniqueness of both right and left adjoints up to unique natural isomorphism; (v) terminal and initial objects, binary products and coproducts, equalizers, uniqueness of limits up to unique isomorphism, preservation of limits by right adjoints and covariant hom-functors, and preservation of colimits by left adjoints; and (vi) monads induced by adjunctions together with the Kleisli category construction and canonical Kleisli adjunction recovering any given monad. All 35 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero custom axioms, and zero uses of \texttt{Classical.choice} (13 use no axioms, 5 use only \texttt{Quot.sound}, and 17 use \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

Category theory organizes mathematical structures and their morphisms through functors, natural transformations, universal properties, and adjunctions \cite{eilenberg1945,kan1958,maclane1998,awodey2010,riehl2016}. Its foundational theorems are notable for their conceptual economy: almost every argument reduces to equational reasoning with associativity, identities, and naturality squares, making the theory especially well-suited to constructive, kernel-checked formalization without classical choice.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{CategoryYoneda.lean}, namespace \texttt{CategoryTheory}) with zero Mathlib or external package dependencies. Every definition, construction, and theorem is verified directly against the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and complete \texttt{\#print axioms} audit of 35 headline declarations are archived in \texttt{anc/verification.log}.

\section{Categories, Isomorphisms, and Basic Constructions}

All definitions are universe-polymorphic over object universe $u$ and morphism universe $v$.

\begin{definition}[Category and Isomorphism]
A \emph{category} $\mathcal{C}$ (\texttt{Category C}) consists of a type of objects $C : \mathsf{Type}\,u$, hom-types $\mathrm{Hom}(X, Y) : \mathsf{Type}\,v$ (written $X \longrightarrow Y$), identity morphisms $\mathrm{id}_X : X \longrightarrow X$ (written $\mathbf{1}_X$), and diagrammatic composition $\gg : (X \longrightarrow Y) \to (Y \longrightarrow Z) \to (X \longrightarrow Z)$ satisfying left identity, right identity, and associativity.

An \emph{isomorphism} $e : X \cong Y$ (\texttt{Iso X Y}) consists of morphisms $e.\mathrm{hom} : X \longrightarrow Y$ and $e.\mathrm{inv} : Y \longrightarrow X$ such that $e.\mathrm{hom} \gg e.\mathrm{inv} = \mathbf{1}_X$ and $e.\mathrm{inv} \gg e.\mathrm{hom} = \mathbf{1}_Y$.
\end{definition}

Inverses of morphisms are unique (\texttt{Iso.inv\_unique}): if $g_1 \gg f = \mathbf{1}_Y$ and $f \gg g_2 = \mathbf{1}_X$, then $g_1 = g_2$. Consequently, two isomorphisms $e_1, e_2 : X \cong Y$ are equal whenever $e_1.\mathrm{hom} = e_2.\mathrm{hom}$ (\texttt{Iso.ext}). Isomorphisms form an equivalence relation via \texttt{Iso.refl}, \texttt{Iso.symm}, and \texttt{Iso.trans}.

To state the Yoneda lemma and hom-set adjunctions constructively without assuming universe equality between hom-types, we define a universe-polymorphic structure \texttt{Bijection} $\alpha\,\beta$ storing mutually inverse functions $\mathrm{toFun} : \alpha \to \beta$ and $\mathrm{invFun} : \beta \to \alpha$, together with proofs of injectivity, surjectivity, reflexivity, symmetry, and transitivity.

We instantiate three standard categorical constructions:
\begin{itemize}
\item \emph{Opposite category} $\mathcal{C}^{\mathrm{op}}$ (\texttt{OppositeCat C}), with $\mathrm{Hom}_{\mathcal{C}^{\mathrm{op}}}(X, Y) := \mathrm{Hom}_{\mathcal{C}}(Y.\mathrm{unop}, X.\mathrm{unop})$ and reversed composition.
\item \emph{Product category} $\mathcal{C} \times \mathcal{D}$ (\texttt{ProductCat C D}), with pairwise hom-types, identities, and composition.
\item \emph{Category of types} $\mathsf{Type}_u$ (\texttt{TypeCat}), with functions as morphisms and diagrammatic function composition, together with explicit conversions\\
\texttt{TypeCat.isoOfBijection} and \texttt{TypeCat.bijectionOfIso} (using \texttt{funext} from \texttt{Quot.sound}).
\end{itemize}

\section{Functors, Natural Transformations, and the Interchange Law}

\begin{definition}[Functors and Natural Transformations]
A (covariant) \emph{functor} $F : \mathcal{C} \to \mathcal{D}$ (\texttt{Functor C D}) assigns to each object $X \in \mathcal{C}$ an object $F(X) \in \mathcal{D}$ and to each morphism $f : X \longrightarrow Y$ a morphism $F(f) : F(X) \longrightarrow F(Y)$ preserving identities and composition. The identity functor (\texttt{Functor.id}) and diagrammatic composition $F \ggg G$ (\texttt{Functor.comp}) are marked \texttt{abbrev} so that their object and morphism projections reduce definitionally during tactic rewriting.

A \emph{natural transformation} $\alpha : F \Longrightarrow G$ (\texttt{NatTrans F G}) between parallel functors $F, G : \mathcal{C} \to \mathcal{D}$ is a family of components $\alpha_X : F(X) \longrightarrow G(X)$ such that for every $f : X \longrightarrow Y$,
\[
F(f) \gg \alpha_Y = \alpha_X \gg G(f).
\]
\end{definition}

Every functor preserves isomorphisms via \texttt{Functor.mapIso} (\texttt{Functor.preserves\_iso}), and every functor $F : \mathcal{C} \to \mathcal{D}$ induces an opposite functor $F^{\mathrm{op}} : \mathcal{C}^{\mathrm{op}} \to \mathcal{D}^{\mathrm{op}}$ (\texttt{Functor.op}). Two natural transformations are equal iff all their components coincide (\texttt{NatTrans.ext}).

For natural transformations we define the identity (\texttt{NatTrans.id}), vertical composition $\alpha \cdot \beta$ (\texttt{NatTrans.vcomp}), horizontal composition $\alpha * \beta$ (\texttt{NatTrans.hcomp}) given at $X$ by $H(\alpha_X) \gg \beta_{G(X)}$, and left/right whiskering (\texttt{whiskerLeft}, \texttt{whiskerRight}). By naturality of $\beta$, horizontal composition admits the equivalent formula $(\alpha * \beta)_X = \beta_{F(X)} \gg K(\alpha_X)$ (\texttt{hcomp\_app\_alt}).

\begin{theorem}[Interchange Law]
For composable natural transformations $\alpha : F \Longrightarrow G$, $\alpha' : G \Longrightarrow H$ between functors $\mathcal{C} \to \mathcal{D}$ and $\beta : K \Longrightarrow L$, $\beta' : L \Longrightarrow M$ between functors $\mathcal{D} \to \mathcal{E}$,
\[
(\alpha \cdot \alpha') * (\beta \cdot \beta') = (\alpha * \beta) \cdot (\alpha' * \beta')
\qquad (\texttt{NatTrans.interchange\_law}).
\]
\end{theorem}
\begin{proof}
At any object $X \in \mathcal{C}$, functoriality of $K$ and associativity rewrite the left-hand side to $K(\alpha_X) \gg (K(\alpha'_X) \gg \beta_{H(X)}) \gg \beta'_{H(X)}$. Applying naturality of $\beta$ to $\alpha'_X$ yields $K(\alpha_X) \gg (\beta_{G(X)} \gg L(\alpha'_X)) \gg \beta'_{H(X)}$, which reassociates to the right-hand side.
\end{proof}

Functors $\mathcal{C} \to \mathcal{D}$ and natural transformations form the functor category $[\mathcal{C}, \mathcal{D}]$ (\texttt{FunctorCat C D}). Isomorphisms in $[\mathcal{C}, \mathcal{D}]$ are natural isomorphisms (\texttt{NatIso}), which correspond to natural families of component isomorphisms (\texttt{NatIso.ofComponents}, \texttt{NatIso.app}).

\section{The Yoneda Lemma and Representability}

For a category $\mathcal{C}$ with hom-types in $\mathsf{Type}\,v$ and any object $A \in \mathcal{C}$, we define the covariant hom-functor $\mathrm{Hom}(A, -) : \mathcal{C} \to \mathsf{Type}_v$ (\texttt{covHom A}) and contravariant hom-functor $\mathrm{Hom}(-, A) : \mathcal{C}^{\mathrm{op}} \to \mathsf{Type}_v$ (\texttt{contraHom A}). Assembling these into functors yields the Yoneda embedding $y : \mathcal{C} \to [\mathcal{C}^{\mathrm{op}}, \mathsf{Type}_v]$ (\texttt{yoneda}) and the co-Yoneda embedding $\mathcal{C}^{\mathrm{op}} \to [\mathcal{C}, \mathsf{Type}_v]$ (\texttt{coyoneda}).

\begin{theorem}[Yoneda and Coyoneda Lemmas]
Let $\mathcal{C}$ be a category and $A \in \mathcal{C}$.
\begin{enumerate}
\item For every covariant functor $F : \mathcal{C} \to \mathsf{Type}_v$, evaluation at $\mathbf{1}_A$ yields an explicit bijection
\[
\mathrm{Nat}(\mathrm{Hom}(A, -), F) \;\cong\; F(A) \qquad (\texttt{yonedaEquiv}),
\]
with inverse sending $x \in F(A)$ to the natural transformation $f \mapsto F(f)(x)$. This bijection is natural in both $A$ (\texttt{yoneda\_natural\_in\_obj}) and $F$ (\texttt{yoneda\_natural\_in\_functor}), packaged as \texttt{yoneda\_lemma}.
\item Dually, for every presheaf $F : \mathcal{C}^{\mathrm{op}} \to \mathsf{Type}_v$, evaluation at $\mathbf{1}_A$ yields an explicit bijection
\[
\mathrm{Nat}(\mathrm{Hom}(-, A), F) \;\cong\; F(A^{\mathrm{op}}) \qquad (\texttt{coyonedaEquiv}),
\]
natural in both $A$ (\texttt{coyoneda\_natural\_in\_obj}) and $F$ (\texttt{coyoneda\_natural\_in\_functor}), packaged as \texttt{coyoneda\_lemma}.
\end{enumerate}
\end{theorem}
\begin{proof}
For the right inverse, functoriality gives $F(\mathbf{1}_A)(x) = x$. For the left inverse, given $\alpha : \mathrm{Hom}(A, -) \Longrightarrow F$ and $f : A \longrightarrow X$, naturality of $\alpha$ along $f$ applied to $\mathbf{1}_A$ states $\alpha_X(\mathbf{1}_A \gg f) = F(f)(\alpha_A(\mathbf{1}_A))$, so $\alpha_X(f) = F(f)(\alpha_A(\mathbf{1}_A))$ by left identity. Naturality in $A$ follows similarly from naturality of $\alpha$ along $g : A \longrightarrow A'$, and naturality in $F$ holds definitionally. The contravariant version is proved symmetrically.
\end{proof}

Applying \texttt{coyonedaEquiv} to $F = \mathrm{Hom}(-, B)$ yields the explicit bijection
\[
\mathrm{Hom}_{\mathcal{C}}(A, B) \;\cong\; \mathrm{Nat}(y(A), y(B)) \qquad (\texttt{yoneda\_fully\_faithful})
\]
whose forward map is the action of \texttt{yoneda} on morphisms.

\begin{corollary}[Properties of the Yoneda Embedding and Representability]
\leavevmode
\begin{enumerate}
\item The Yoneda embedding $y$ is faithful (\texttt{yoneda\_faithful}), full (\texttt{yoneda\_full}), and reflects isomorphisms (\texttt{yoneda\_reflects\_iso}): any natural isomorphism $y(A) \cong y(B)$ is induced by an isomorphism $A \cong B$.
\item Any two representations $R_1, R_2$ of a covariant functor $F : \mathcal{C} \to \mathsf{Type}_v$ (\texttt{Representable F}) have uniquely isomorphic representing objects $e : R_1.\mathrm{obj} \cong R_2.\mathrm{obj}$ intertwining the representing natural isomorphisms (\texttt{rep\_unique\_iso}).
\item Dually, any two representations $R_1, R_2$ of a presheaf $F : \mathcal{C}^{\mathrm{op}} \to \mathsf{Type}_v$ (\texttt{Corepresentable F}) have uniquely isomorphic representing objects $e : R_1.\mathrm{obj} \cong R_2.\mathrm{obj}$ such that $R_1.\mathrm{iso} \cdot R_2.\mathrm{iso}^{-1} = y(e)$ (\texttt{corep\_unique\_iso}).
\end{enumerate}
\end{corollary}

Notably, every single declaration in this section uses only \texttt{propext} and \texttt{Quot.sound} (and naturality in $F$ uses only \texttt{Quot.sound}), with zero dependence on \texttt{Classical.choice}.

\section{Adjunctions: Equivalence and Uniqueness}

We formalize both standard definitions of an adjunction $F \dashv G$ between functors $F : \mathcal{C} \to \mathcal{D}$ and $G : \mathcal{D} \to \mathcal{C}$ \cite{kan1958}:
\begin{itemize}
\item A \emph{hom-set adjunction} (\texttt{HomAdjunction F G}) provides a family of bijections $\varphi_{X,Y} : (F(X) \longrightarrow Y) \cong (X \longrightarrow G(Y))$ natural in both $X$ and $Y$. From it we derive inverse naturality (\texttt{inv\_naturality\_left}, \texttt{inv\_naturality\_right}), the unit $\eta_X := \varphi_{X,F(X)}(\mathbf{1}_{F(X)})$, and the counit $\varepsilon_Y := \varphi_{G(Y),Y}^{-1}(\mathbf{1}_{G(Y)})$, as well as the formulas\\
$\varphi(g) = \eta_X \gg G(g)$ (\texttt{toFun\_eq\_unit\_map}) and $\varphi^{-1}(k) = F(k) \gg \varepsilon_Y$ (\texttt{invFun\_eq\_map\_counit}).
\item A \emph{unit--counit adjunction} (\texttt{UnitCounitAdjunction F G}) provides natural transformations $\eta : \mathrm{Id}_{\mathcal{C}} \Longrightarrow (F \ggg G)$ and $\varepsilon : (G \ggg F) \Longrightarrow \mathrm{Id}_{\mathcal{D}}$ satisfying the triangle identities:
\[
F(\eta_X) \gg \varepsilon_{F(X)} = \mathbf{1}_{F(X)}
\qquad\text{and}\qquad
\eta_{G(Y)} \gg G(\varepsilon_Y) = \mathbf{1}_{G(Y)}.
\]
\end{itemize}

\begin{theorem}[Equivalence and Composition of Adjunctions]
\leavevmode
\begin{enumerate}
\item There is an explicit bijection between \texttt{HomAdjunction F G} and \texttt{UnitCounitAdjunction F G} (\texttt{adjunction\_equiv\_unit\_counit}).
\item Adjunctions compose: given $F_1 \dashv G_1$ and $F_2 \dashv G_2$, we obtain $(F_1 \ggg F_2) \dashv (G_2 \ggg G_1)$ (\texttt{HomAdjunction.comp}).
\end{enumerate}
\end{theorem}
\begin{proof}
Given a hom-set adjunction, the triangle identities follow directly from naturality of $\varphi$ and $\varphi^{-1}$ applied to $\eta_X$ and $\varepsilon_Y$. Conversely, given $(\eta, \varepsilon)$ satisfying the triangle identities, setting $\varphi(g) = \eta_X \gg G(g)$ and $\varphi^{-1}(k) = F(k) \gg \varepsilon_Y$ gives mutually inverse natural bijections by naturality of $\eta, \varepsilon$ and the triangle identities. Round-trip equality follows from \texttt{toFun\_eq\_unit\_map} in one direction and from the identity laws of $F$ and $G$ in the other. Composition chains the two hom-set bijections via \texttt{Bijection.trans}.
\end{proof}

\begin{theorem}[Uniqueness of Adjoints]
\leavevmode
\begin{enumerate}
\item If $A_1 : F \dashv G_1$ and $A_2 : F \dashv G_2$, then there exists a unique natural isomorphism $\alpha : G_1 \cong G_2$ such that $A_2.\varphi(f) = A_1.\varphi(f) \gg \alpha_Y$ for all $f : F(X) \longrightarrow Y$ (\texttt{right\_adjoint\_unique}).
\item Dually, if $A_1 : F_1 \dashv G$ and $A_2 : F_2 \dashv G$, then there exists a unique natural isomorphism $\alpha : F_1 \cong F_2$ such that $A_1.\varphi^{-1}(k) = \alpha_X \gg A_2.\varphi^{-1}(k)$ for all $k : X \longrightarrow G(Y)$ (\texttt{left\_adjoint\_unique}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), define $\alpha_Y := A_2.\varphi(A_1.\varepsilon_Y) : G_1(Y) \longrightarrow G_2(Y)$ and $\psi_Y := A_1.\varphi(A_2.\varepsilon_Y) : G_2(Y) \longrightarrow G_1(Y)$. Naturality follows from naturality of the counits and hom-set bijections. Compatibility $A_2.\varphi(f) = A_1.\varphi(f) \gg \alpha_Y$ follows from $f = F(A_1.\varphi(f)) \gg A_1.\varepsilon_Y$ and left naturality of $A_2.\varphi$. Substituting $f = A_1.\varepsilon_Y$ and $f = A_2.\varepsilon_Y$ yields both inverse laws and uniqueness. Part (2) is dual, using the units and inverse hom-set bijections.
\end{proof}

\section{Universal Properties, Limits, and Preservation by Adjoints}

We formalize the core limit and colimit shapes via their universal properties: terminal objects (\texttt{TerminalObj}), initial objects (\texttt{InitialObj}), binary products (\texttt{BinaryProduct}), binary coproducts (\texttt{BinaryCoproduct}), and equalizers (\texttt{Equalizer}). Each limit shape is shown to be unique up to unique isomorphism commuting with its canonical structure maps (\texttt{terminal\_unique\_iso},\\ \texttt{product\_unique\_iso}, \texttt{equalizer\_unique\_iso}), using zero axioms.

\begin{theorem}[Right Adjoints Preserve Limits; Left Adjoints Preserve Colimits]
Let $F \dashv G$ be a hom-set adjunction between $\mathcal{C}$ and $\mathcal{D}$.
\begin{enumerate}
\item $G$ preserves terminal objects (\texttt{right\_adjoint\_preserves\_terminal}), binary products\\ (\texttt{right\_adjoint\_preserves\_product}), and equalizers\\ (\texttt{right\_adjoint\_preserves\_equalizer}).
\item Dually, $F$ preserves initial objects (\texttt{left\_adjoint\_preserves\_initial}) and binary coproducts\\ (\texttt{left\_adjoint\_preserves\_coproduct}).
\item For every $A \in \mathcal{C}$, the covariant hom-functor $\mathrm{Hom}(A, -) : \mathcal{C} \to \mathsf{Type}_v$ preserves terminal objects (\texttt{covHom\_preserves\_terminal}), binary products (\texttt{covHom\_preserves\_product}), and equalizers (\texttt{covHom\_preserves\_equalizer}).
\end{enumerate}
\end{theorem}
\begin{proof}
Each preservation result transports the universal property across the adjunction bijection (or pointwise application for $\mathrm{Hom}(A, -)$). For instance, given a binary product $P$ of $A$ and $B$ in $\mathcal{D}$, morphisms $f : X \longrightarrow G(A)$ and $g : X \longrightarrow G(B)$ transpose via $\varphi^{-1}$ to $F(X) \longrightarrow A$ and $F(X) \longrightarrow B$, pair via $P.\mathrm{lift}$ to $F(X) \longrightarrow P.\mathrm{obj}$, and transpose back via $\varphi$ to $X \longrightarrow G(P.\mathrm{obj})$. Right naturality of $\varphi$ and $\varphi^{-1}$ establishes both projection identities and extensionality. All five adjoint-preservation constructions depend on zero axioms; the hom-functor preservation results use only \texttt{Quot.sound} (for \texttt{funext}).
\end{proof}

\section{Monads from Adjunctions and the Kleisli Construction}

\begin{definition}[Monad]
A \emph{monad} $(T, \eta, \mu)$ on a category $\mathcal{C}$ (\texttt{Monad C}) consists of an endofunctor $T : \mathcal{C} \to \mathcal{C}$ and natural transformations $\eta : \mathrm{Id}_{\mathcal{C}} \Longrightarrow T$ and $\mu : (T \ggg T) \Longrightarrow T$ satisfying associativity $T(\mu_X) \gg \mu_X = \mu_{T(X)} \gg \mu_X$, left unit $\eta_{T(X)} \gg \mu_X = \mathbf{1}_{T(X)}$, and right unit $T(\eta_X) \gg \mu_X = \mathbf{1}_{T(X)}$.
\end{definition}

\begin{theorem}[Adjunction--Monad Correspondence and Kleisli Resolution]
\leavevmode
\begin{enumerate}
\item Every adjunction $F \dashv G$ induces a monad $(F \ggg G, \eta, \mu)$ on $\mathcal{C}$ with $\mu_X = G(\varepsilon_{F(X)})$ (\texttt{UnitCounitAdjunction.toMonad}, \texttt{HomAdjunction.toMonad},\\ \texttt{adjunction\_induces\_monad}).
\item Conversely, every monad $M = (T, \eta, \mu)$ on $\mathcal{C}$ determines its \emph{Kleisli category} $\mathcal{C}_M$ (\texttt{KleisliObj M}), with objects copied from $\mathcal{C}$, morphisms $\mathrm{Hom}_{\mathcal{C}_M}(X, Y) := \mathrm{Hom}_{\mathcal{C}}(X, T(Y))$, identity $\eta_X$, and Kleisli composition $f \gg_M g := f \gg T(g) \gg \mu_Z$. The free and forgetful functors $F_M : \mathcal{C} \to \mathcal{C}_M$ and $U_M : \mathcal{C}_M \to \mathcal{C}$ form an adjunction $F_M \dashv U_M$ (\texttt{Monad.kleisliAdjunction}) whose induced monad agrees with $M$ on functor, unit, and multiplication (\texttt{kleisli\_induces\_same\_monad}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), naturality and associativity of $\mu$ follow from functoriality of $G$ and naturality of $\varepsilon$; the left unit law is the right triangle identity at $F(X)$, and the right unit law follows from the left triangle identity at $X$ via $G(\mathbf{1}_{F(X)}) = \mathbf{1}_{G(F(X))}$. For (2), the category axioms for $\mathcal{C}_M$ and functoriality of $F_M, U_M$ follow directly from the monad laws \cite{kleisli1965}. The adjunction bijection is the identity on $\mathrm{Hom}_{\mathcal{C}}(X, T(Y))$, and checking the induced monad gives $\eta'_X = \eta_X$, $\mu'_X = T(\mathbf{1}_{T(X)}) \gg \mu_X = \mu_X$, and $T'(f) = T(f \gg \eta_Y) \gg \mu_Y = T(f)$ by the right unit law.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CategoryYoneda.lean} (1{,}482 lines, 69{,}332 bytes) compile under Lean~4.37.1 with zero imports, zero warnings, zero \texttt{sorry}s, zero custom axioms, and zero uses of \texttt{Classical.choice}. Table~\ref{tab:axioms} lists every one of the 35 \texttt{\#print axioms} checks recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (\texttt{CategoryTheory.*}) & Verified Axioms \\
\midrule
\texttt{Iso.ext} & \emph{none} \\
\texttt{Iso.inv\_unique} & \emph{none} \\
\texttt{Functor.preserves\_iso} & \emph{none} \\
\texttt{NatTrans.interchange\_law} & \texttt{propext, Quot.sound} \\
\texttt{NatTrans.hcomp\_app\_alt} & \texttt{propext, Quot.sound} \\
\texttt{yoneda\_natural\_in\_obj} & \texttt{propext, Quot.sound} \\
\texttt{yoneda\_natural\_in\_functor} & \texttt{Quot.sound} \\
\texttt{yoneda\_lemma} & \texttt{propext, Quot.sound} \\
\texttt{coyoneda\_natural\_in\_obj} & \texttt{propext, Quot.sound} \\
\texttt{coyoneda\_natural\_in\_functor} & \texttt{Quot.sound} \\
\texttt{coyoneda\_lemma} & \texttt{propext, Quot.sound} \\
\texttt{yoneda\_faithful} & \texttt{propext, Quot.sound} \\
\texttt{yoneda\_full} & \texttt{propext, Quot.sound} \\
\texttt{rep\_unique\_iso} & \texttt{propext, Quot.sound} \\
\texttt{corep\_unique\_iso} & \texttt{propext, Quot.sound} \\
\texttt{HomAdjunction.inv\_naturality\_left} & \emph{none} \\
\texttt{HomAdjunction.inv\_naturality\_right} & \emph{none} \\
\texttt{HomAdjunction.toFun\_eq\_unit\_map} & \texttt{propext, Quot.sound} \\
\texttt{HomAdjunction.invFun\_eq\_map\_counit} & \texttt{propext, Quot.sound} \\
\texttt{adjunction\_equiv\_unit\_counit} & \texttt{propext, Quot.sound} \\
\texttt{right\_adjoint\_unique} & \texttt{propext, Quot.sound} \\
\texttt{left\_adjoint\_unique} & \texttt{propext, Quot.sound} \\
\texttt{terminal\_unique\_iso} & \emph{none} \\
\texttt{right\_adjoint\_preserves\_terminal} & \emph{none} \\
\texttt{left\_adjoint\_preserves\_initial} & \emph{none} \\
\texttt{product\_unique\_iso} & \emph{none} \\
\texttt{right\_adjoint\_preserves\_product} & \emph{none} \\
\texttt{left\_adjoint\_preserves\_coproduct} & \emph{none} \\
\texttt{equalizer\_unique\_iso} & \emph{none} \\
\texttt{right\_adjoint\_preserves\_equalizer} & \emph{none} \\
\texttt{covHom\_preserves\_terminal} & \texttt{Quot.sound} \\
\texttt{covHom\_preserves\_product} & \texttt{Quot.sound} \\
\texttt{covHom\_preserves\_equalizer} & \texttt{Quot.sound} \\
\texttt{adjunction\_induces\_monad} & \texttt{propext, Quot.sound} \\
\texttt{kleisli\_induces\_same\_monad} & \texttt{propext, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 35 audited declarations in \texttt{CategoryYoneda.lean} (namespace \texttt{CategoryTheory}), matching \texttt{anc/verification.log} verbatim. Zero declarations use \texttt{Classical.choice}.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}